\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{017}
\newcommand{\PLversion}{1.0.5}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{cream}{HTML}{F9E8B8}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Uniqueness at the First Mills Number on Fourteen Vertices},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Uniqueness of the Barker support and all attaining weights at the first Mills number on fourteen vertices.},
  pdfkeywords={intersecting hypergraphs, fractional matchings, covering designs, Mills numbers, MSC 05B40, 05C65}}
\title{Uniqueness at the First Mills Number\\on Fourteen Vertices}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
The largest fractional matching mass of an intersecting hypergraph on fourteen vertices is \(23/7\). We classify all nonnegative real edge weights attaining this value. Up to a permutation of the vertices, its positive support is the fourteen incidence patterns in Colin Barker's covering of 69 points by fourteen blocks of size 21. With vertex capacity one, the weights are \(5/21\) on nine four-edges, \(3/21\) on two four-edges, and \(6/21\) on three five-edges. Equality in the load bounds forces a split point and four groups of three vertices. Nine transversals of these groups reconstruct the support. A strict fractional cover excludes additional positive edges after sparse reduction. For integral point multiplicities the equality cases are precisely the uniform replications of Barker's patterns. The classification for unrestricted support is formally verified in Lean~4.
\end{abstract}
\PLsubjects{intersecting hypergraphs, fractional matchings, covering designs, Mills numbers}{05B40, 05C65}

\section{Related work and the equality question}
Let \(V\) have fourteen elements. An intersecting support \(\mathcal S\) consists of distinct nonempty subsets of \(V\), every two of which intersect. Assign each member \(A\) a positive real weight \(w_A\). Write \(\ell_v=\sum_{A\ni v}w_A\) for the load at \(v\). Zero-weight edges can be discarded and repeated incidence patterns can be merged by adding their weights. We allow isolated vertices. A vertex permutation acts on all edges simultaneously.

For a probability distribution on the edges, the least possible maximum load is the first Mills number \(M_1(14)\) \cite{mills,gk}. The equivalent unit-capacity problem maximizes the sum of the weights subject to \(\ell_v\le1\) for every \(v\). Hall, Horsley and Stinson give the same formulation for the data limit in all-to-all comparison and characterize equality in two families of projective-plane parameters \cite{hhs}. F\"uredi's conjecture on \(q^2+q+2\) vertices predicts the optimal value for a different family \cite{furedi90,furedi94}. At \(q=3\), the exact values \(M_1(14)=7/23\) and \(23/7\) for the unit-capacity maximum were proved in Project Lemma 001 \cite{lemma001}.

Barker exhibited a covering of 69 points by fourteen 21-subsets in 2008 \cite{barker}. Represent each point by the indices of the blocks through it. The fourteen resulting patterns, with multiplicities \(m_A\), give an optimal weighting \(m_A/21\). We ask which other weighted supports attain equality. Write \(\mathcal B\) for the support of Barker's patterns in the numbering of Project Lemma 001.

\begin{theorem}\label{thm:classification}
Suppose \(\ell_v\le1\) for every \(v\) and \(\sum_{A\in\mathcal S}w_A=23/7\). There is a permutation \(e\) of \(V\) such that \(\mathcal S=\{e(A):A\in\mathcal B\}\) and \(21w_{e(A)}=m_A\) for every \(A\in\mathcal B\).
\end{theorem}
The theorem determines the positive edges and all their weights under one permutation. An ambient intersecting family can also have edges of weight zero.

\paragraph{Proof route.}
At vertex capacity \(21\), the optimal mass is \(69\). Section~\ref{sec:sparse} treats supports with at most fourteen positive edges. The incidence counts force eleven four-edges and three five-edges. Section~\ref{sec:reconstruct} recovers the two split vertices and four triples. Nine four-edges choose one vertex from each triple. Indexing these transversals by their choices in two triples gives a pair of orthogonal Latin squares from the other two choices. The five other edges adjoin both split vertices to each of three triples and one split vertex at a time to the outside triple.

For an arbitrary optimum, Section~\ref{sec:original} first finds a sparse optimal subfamily inside its support. The price inequality then applies to every edge in the original support. Each edge has price at least \(21\), with equality only for the Barker patterns. The load bound forces equality in the total price bound, so all positive edges belong to the Barker copy. The saturated loads fix their weights, and dividing by \(21\) gives the unit-capacity weights in the theorem.

\section{The sparse equality case}
\label{sec:sparse}

Let $V=\{0,\ldots,13\}$, and let $\mathcal S$ be a family of nonempty subsets of $V$ which meet pairwise. Give its edges positive real weights $w_A$. Write $W=\sum_{A\in\mathcal S}w_A$ and $\ell_x=\sum_{A\ni x}w_A$. We work at $W=69$ and $\ell_x\le21$ for every $x$. In this section assume $|\mathcal S|\le14$.

Summing the loads on an edge $A$ gives the exact identity
\begin{equation}\label{eq:017-overlap}
 \sum_{x\in A}\ell_x
 =69+(|A|-1)w_A+\sum_{B\in\mathcal S\setminus\{A\}}(|A\cap B|-1)w_B.
\end{equation}
The last sum is nonnegative. The cap rules out ranks below four, bounds the weight of a four-edge by $5$, and bounds the weight of a five-edge by $9$.

Call edges of size at least five high. Let $F$ be the family of four-edges, let $G=\mathcal S\setminus F$, and let $t=|F|$. Put
\[
 H=\sum_{A\in G}w_A,\qquad
 E=\sum_{A\in G}(|A|-4)w_A,\qquad
 S=\sum_{x\in V}(21-\ell_x)=18-E.
\]
Thus $0\le H\le E\le18$. The four-edge mass is at least $51$, so $11\le t\le14$. To measure how far the four-edges fall short of their individual cap, write $\delta_A=5-w_A$ for $A\in F$, and put $D=\sum_{A\in F}\delta_A=5t-69+H$. Each vertex has load at least $21-S=3+E>H$, so its four-edge degree $d_x$ is positive. On a four-edge, \eqref{eq:017-overlap} bounds the overlap sum by $3\delta_A$.

\subsection{The total deficit and the outside vertices}

Suppose $D<4$. Five four-edges at a vertex contribute at least $25-D>21$, so $d_x\le4$ for every $x$. Each $A\in F$ satisfies $\sum_{x\in A}d_x\ge t+3$, by counting intersections with all four-edges including $A$. Applying this inequality to a four-edge through $x$ gives $d_x\ge t-9$. Consequently
\[
 (t-9)(56-4t)\le\sum_{x\in V}d_x(4-d_x)
 =\sum_{A\in F}\sum_{x\in A}(4-d_x)\le t(13-t).
\]
The four choices $11,12,13,14$ for $t$ would require $24\le22$, $24\le12$, $16\le0$, or $0\le-14$, respectively. Hence $D\ge4$.

A vertex $x$ outside all high edges has degree $d=d_x\ge5$. To see this, sum the loads on the three other vertices of each of the $d$ four-edges through $x$. Every edge missing $x$ meets each of these four-edges, and each incident edge contributes three copies of its own weight. Thus $63d\ge 69d+(3-d)\ell_x$. For $1\le d\le3$ this gives $63d\ge69d$. For $d=4$ it gives $252\ge276-21$. Both are impossible. The incident deficit at $x$ is therefore $5d-\ell_x\ge4$. If $G$ is nonempty, every four-edge meets at least one high edge. Its deficit is then counted at most three times on the complement of the high edges. Any set $O$ of outside vertices satisfies
\begin{equation}\label{eq:017-outside}
 4|O|\le\sum_{A\in F}|A\cap O|\delta_A\le3D.
\end{equation}

\subsection{Eliminating twelve or more four-edges}

Suppose $t\ge12$. There are at most two high edges. With none, $D=5t-69\le1$. With one, its weight is $H\ge8$ because $t\le13$ and $D\ge4$. The bound $E\le18$ restricts its rank to five or six. In rank five its weight is at most $9$ by \eqref{eq:017-overlap}. In rank six $2H\le18$ gives the same bound. Hence $D\le5$. There are at least eight outside vertices, contradicting \eqref{eq:017-outside}.

With two high edges, $t=12$ and $H=D+9\ge13$. If both ranks were at least six, then $E\ge2H\ge26$. At least one is a five-edge and has weight at most $9$. The other weighs at least $4$. If its rank were at least seven, then $E\ge H+2\cdot4\ge21$. In rank six, $E=2H-w_A$ for the five-edge $A$, so $H\le27/2$ and $D\le9/2$. The two edges meet, so their union has size at most ten. The four or more outside vertices would require $16\le3D\le27/2$. Thus both high edges are five-edges.

Call them $A,B$. Set $J=A\cap B$, $j=|J|$, and $O=V\setminus(A\cup B)$. Then $|O|=4+j$, $H=E$, and $D=H-9\le9$. Equation \eqref{eq:017-outside} gives $j\in\{1,2\}$. Write $m$ for the number of four-edges meeting $J$ and $D_J$ for their total deficit. A four-edge missing $J$ has at most two vertices in $O$, since it must meet $A$ and $B$ at distinct vertices. A four-edge meeting $J$ has at most three outside vertices. Summing outside degrees and deficits gives
\begin{equation}\label{eq:017-twoquint}
 5|O|\le24+m,\qquad 4|O|\le2D+D_J.
\end{equation}

If $j=2$, then $D\ge8$ by \eqref{eq:017-outside}, so $H\ge17$. At least six four-edges meet $J$ by \eqref{eq:017-twoquint}. Their total weight is at least $30-D\ge21$. Every vertex in $J$ already receives $H$ from the high edges, leaving at most $2(21-H)\le8$ for these four-edges on $J$. This is a contradiction.

Suppose $J=\{x\}$ and write $s_x=21-\ell_x$. The load at $x$ gives $D_J=5m-21+H+s_x$. If $m\ge3$, then $H+5m-D_J\ge H+15-D=24$, contrary to the cap. If $m\le1$, the second inequality in \eqref{eq:017-twoquint} yields
\[
 20\le 2D+D_J\le-34+3H+s_x=20-3S+s_x.
\]
Since $0\le s_x\le S$, we get $S=0$ and $H=18$. Both five-edges then have weight $9$. We use the following obstruction to dispose of this possibility and also to rule out two high edges at $t=11$.

\paragraph{Two high edges when one five-edge has weight nine.}
Suppose $G=\{A,B\}$ and $A$ is a five-edge of weight $9$. In \eqref{eq:017-overlap}, $69+4\cdot9=105=5\cdot21$. Every vertex in $A$ has load $21$, and positivity forces every other edge to meet $A$ exactly once. In particular $A\cap B=\{x\}$. The already established positivity of $d_x$ gives a four-edge through $x$. Each $y\in A\setminus\{x\}$ receives $9$ from $G$ and needs $12$ from four-edges, so it belongs to at least three four-edges. Each such four-edge misses $x$ and meets $A\setminus\{x\}$ in exactly one vertex. This requires at least twelve four-edges missing $x$, plus one through $x$. When $G$ has two edges, $t\le12$, a contradiction.

It remains to consider $j=1,m=2$ in the twelve-four case. The other ten four-edges have total deficit $D-D_J=2-s_x\le2$. If two of them, $P,Q$, met twice or more, their overlap bounds would imply $5-\delta_Q\le3\delta_P$ and $5-\delta_P\le3\delta_Q$. Thus $\delta_P+\delta_Q\ge5/2$, impossible. Further, $20\le3D$ gives $H\ge47/3$, so each high edge weighs at least $20/3$ because the other weighs at most $9$. The overlap bound of any of the ten four-edges is at most $6$, so it meets each high edge exactly once. Each of the ten therefore has a unique vertex in $A\setminus\{x\}$ and an outside pair. For a fixed vertex in $A\setminus\{x\}$ the outside pairs must be disjoint, since two of these four-edges meet in only one vertex. Five outside vertices permit at most two such pairs per vertex in $A\setminus\{x\}$. The four vertices there accommodate at most eight four-edges, a contradiction.

\subsection{The eleven-four profile}

We have proved $t=11$. Then $D=H-14\ge4$ and $H\le E\le18$ give $D=4$ and $H=E=18$. Every high edge has rank five, since $E-H=\sum_{A\in G}(|A|-5)w_A=0$ and weights are positive. All loads are $21$ because $S=0$. There are at most three high edges. Their mass and weight cap require at least two. Two would both weigh $9$, so the preceding obstruction gives $|G|=3$.

Let $O$ be the outside set. Three pairwise intersecting five-edges cover at most thirteen vertices. Equation \eqref{eq:017-outside} gives $1\le |O|\le3$. Call a four-edge good if its weight is $5$, and bad if its weight is below $5$. At least one is bad, since $D=4$. Every outside vertex has degree exactly five, since its incident deficit is at least $5d_x-21$ and at most $4$. It lies in every bad edge, as its incident deficit equals $4$.

A good edge meets every other edge once by \eqref{eq:017-overlap}. Since each bad edge contains $O$, a good edge contains at most one vertex of $O$. It meets each of the three high edges once and has four vertices, so it contains exactly one outside vertex. Write $o=|O|$ and let $b$ be the number of bad four-edges. Counting incidences with $O$ gives
\[
 5o=ob+(11-b).
\]
For $o=1$ this gives $5=11$, and for $o=2$ it gives $10=11+b$. Thus $o=3$, $b=2$, and nine four-edges are good.

\section{Reconstructing the Barker support}
\label{sec:reconstruct}

The bad edges have the form $O\cup\{x\}$ and $O\cup\{y\}$, with $x\ne y$. Every high edge meets both, and it avoids $O$, so each contains $x,y$. Remove $x,y$ from the three high edges. The three resulting sets each have size three and their union has size nine, since the high edges cover $14-|O|=11$ vertices. They are pairwise disjoint. Together with $O$, they form four groups of size three, disjoint from $\{x,y\}$.

Each good edge avoids $x,y$. If it contained one of them, that vertex would be its only intersection with the union of the high edges, leaving at most two vertices in total because it has just one outside vertex. Thus every good edge is a transversal of the four groups. Two of the nine transversals agree in exactly one group by \eqref{eq:017-overlap}.

Label the symbols in each group by $0,1,2$. On any two groups the nine transversals project bijectively to the nine pairs, since two distinct words cannot agree twice. Index the words by their first two symbols $(i,j)$. The remaining symbols give Latin squares $A(i,j)$ and $B(i,j)$, each with distinct symbols in every row and column. Orthogonality of these squares means that their nine paired entries are distinct. Relabel the two output alphabets independently so both first rows read $0,1,2$. Then permute the last two rows, if necessary, to put the first column of $A$ in the same order. A Latin square with this first row must have its other rows equal to $(1,2,0)$ and $(2,0,1)$ in some order, because these are the two permutations avoiding the first-row symbol in every column. The first-column order fixes $A(i,j)=i+j$ in $\mathbb F_3$. Orthogonality rules out $B=A$, so $B(i,j)=j-i$. Therefore the good words are
\[
 (i,j,i+j,j-i),\qquad i,j\in\mathbb F_3.
\]

This describes the split-point construction of the Barker support. For a direct geometric realization, take the projective plane over $\mathbb F_3$ and split the point $[1:0:0]$ into $x,y$. The four lines through that point give the four groups after removing the point. The remaining nine lines have equations $X+iY+jZ=0$ and are transversals of these groups. They meet pairwise in one vertex outside the split point. With the distinguished group ordered fourth, the preceding normalization gives the displayed array. Adjoin both $x,y$ to three groups for the high edges, and adjoin each of $x,y$ separately to the fourth group for the bad edges.

In the mask numbering of the next section, the four alphabets in Figure~\ref{fig:transversal} are
$(4,10,8)$, $(3,6,9)$, $(12,2,1)$ and $(5,11,7)$, indexed from zero.

\par\medskip\noindent
\begin{minipage}{\linewidth}\small\centering
\setlength{\unitlength}{1pt}
\begin{picture}(450,107)
\PLat{71}{99}{Inputs \((i,j)\)}
\PLat{175}{99}{Outputs \((i+j,j-i)\)}
\PLat{339}{99}{The corresponding transversal}
\PLbar{235}{5}{1}{96}{ice}
\PLbar{41}{32}{83}{23}{ice}
\PLbar{41}{55}{83}{23}{ice}
\PLbar{41}{9}{83}{23}{ice}
\PLbar{97}{32}{27}{23}{cream}
\PLbar{132}{32}{96}{23}{ice}
\PLbar{132}{55}{96}{23}{ice}
\PLbar{132}{9}{96}{23}{ice}
\PLbar{196}{32}{32}{23}{cream}
\PLat{54}{67}{\((0,0)\)}
\PLat{148}{67}{\((0,0)\)}
\PLat{82}{67}{\((0,1)\)}
\PLat{180}{67}{\((1,1)\)}
\PLat{110}{67}{\((0,2)\)}
\PLat{212}{67}{\((2,2)\)}
\PLat{54}{44}{\((1,0)\)}
\PLat{148}{44}{\((1,2)\)}
\PLat{82}{44}{\((1,1)\)}
\PLat{180}{44}{\((2,0)\)}
\PLat{110}{44}{\PLpaint{hot}{\((1,2)\)}}
\PLat{212}{44}{\PLpaint{hot}{\((0,1)\)}}
\PLat{54}{21}{\((2,0)\)}
\PLat{148}{21}{\((2,1)\)}
\PLat{82}{21}{\((2,1)\)}
\PLat{180}{21}{\((0,2)\)}
\PLat{110}{21}{\((2,2)\)}
\PLat{212}{21}{\((1,0)\)}

\PLat{274}{86}{\(T_1\)}\PLat{321}{86}{\(T_2\)}\PLat{368}{86}{\(T_3\)}\PLat{415}{86}{\(O\)}
\put(0,0){\PLpaint{sea}{\linethickness{1.1pt}\qbezier(274,44)(297.5,32.5)(321,21)}}\put(0,0){\PLpaint{sea}{\linethickness{1.1pt}\qbezier(321,21)(344.5,44)(368,67)}}\put(0,0){\PLpaint{sea}{\linethickness{1.1pt}\qbezier(368,67)(391.5,55.5)(415,44)}}
\PLat{274}{67}{\(4\)}
\PLdot{274}{44}{sea}{16}\PLat{274}{44}{\PLpaint{white}{\(10\)}}
\PLat{274}{21}{\(8\)}
\PLat{321}{67}{\(3\)}
\PLat{321}{44}{\(6\)}
\PLdot{321}{21}{sea}{16}\PLat{321}{21}{\PLpaint{white}{\(9\)}}
\PLdot{368}{67}{sea}{16}\PLat{368}{67}{\PLpaint{white}{\(12\)}}
\PLat{368}{44}{\(2\)}
\PLat{368}{21}{\(1\)}
\PLat{415}{67}{\(5\)}
\PLdot{415}{44}{sea}{16}\PLat{415}{44}{\PLpaint{white}{\(11\)}}
\PLat{415}{21}{\(7\)}
\end{picture}
\figtitle{fig:transversal}{The cell \((1,2)\) gives \((1,2,0,1)\), hence the vertices
\(10,9,12,11\). The outside triple \(O\) receives the two split vertices separately.}
\end{minipage}

The loads also determine the weights on this support. Every good edge meets every other edge once. Summing its four loads in \eqref{eq:017-overlap} gives $84=69+3w_A$, so its weight is $5$. Each vertex of a high-edge group occurs in three good edges, by bijective projection onto any two groups. It lies in only one high edge and no bad edge. Its load is therefore $15$ plus the high-edge weight, so each high edge weighs $6$. Each of $x,y$ is in all three high edges and one bad edge. Its load is $18$ plus the bad-edge weight, so each bad edge weighs $3$.

\section{Arbitrary positive support}
\label{sec:original}

Start with any intersecting support of positive real weights at mass $69$ and cap $21$. If its incidence columns in $\mathbb R^{14}$ are dependent, take a nonzero real kernel vector on the current columns. It has both signs, since all columns are nonnegative and nonzero. Move along this kernel vector in the direction of nondecreasing total mass until a weight first reaches zero. The loads are unchanged and the positive support strictly decreases. Repetition produces at most fourteen independent columns. The cap-$21$ mass bound $W\le69$ from Problem~001 ensures the mass stays $69$ throughout. The resulting sparse support is a Barker support inside the original family. Call it $\mathcal B$ after relabeling.

Give the vertices $x,y$ price $3$, the three vertices of $O$ price $6$, and the nine other vertices price $5$. The total price is $69$. For a subset $P$ of $V$, let $c(P)$ be the sum of its vertex prices. We prove
\begin{equation}\label{eq:017-strict-dual}
 P\text{ meets every member of }\mathcal B
 \quad\Longrightarrow\quad c(P)\ge21,
 \qquad
 c(P)=21\quad\Longleftrightarrow\quad P\in\mathcal B
\end{equation}
where the equivalence holds on compatible subsets.

Each old vertex lies on three of the nine transversals. Hence $P$ contains at least three old vertices. If exactly three, they form a group, since vertices from different groups share a transversal. With both split vertices the price is at least $6+15$, with equality only for a high edge. With one, $P$ must meet $O$ to hit the other bad edge. Thus three old vertices give precisely $O$, while four or more give total price at least $3+6+3\cdot5=24$.

Without a split vertex, $P$ hits all four groups. Five or more old vertices cost at least $26$. For four, one per group, let $r_T=|T\cap P|$ on each transversal $T$. Then
\[
 \sum_T r_T=12,\qquad \sum_T \binom{r_T}{2}=6=2\sum_T(r_T-1),
\]
since each pair occurs once. As $\binom r2\le 2(r-1)$ for $1\le r\le4$, with equality only at $1,4$, one transversal contains all four vertices. Its price is $21$.

Every edge of the original support is compatible, so
\[
 21\cdot69\le \sum_{P\in\mathcal S} w_P c(P)
 =\sum_{v\in V} c(\{v\})\ell_v
 \le21\cdot69.
\]
Equality and positivity force every edge of $\mathcal S$ to have price $21$, and every load to be $21$. Equation \eqref{eq:017-strict-dual} and the inclusion $\mathcal B\subseteq\mathcal S$ give $\mathcal S=\mathcal B$. The preceding load equations recover the same weights. For unit-capacity fractional matchings, divide these weights by $21$. For probability weights, divide them by $69$.

\paragraph{A compatible extra edge.}
For example, \(O\cup\{x,y\}\) meets every Barker edge. The nine transversals each meet \(O\), and the other five edges contain \(x\) or \(y\). Adding this edge preserves pairwise intersection. Its price is \(3\cdot6+2\cdot3=24\), so it can carry only weight zero at the optimum.

\subsection{Finite verification}

Table~\ref{tab:masks} gives the Barker edge masks in the numbering of Problem~001.
\[
 \begin{gathered}
 7680,\ 2209,\ 4152,\ 4544,\ 804,\ 2132,\ 1122,\\
 1164,\ 9489,\ 658,\ 2314,\ 8777,\ 12295,\ 10400.
 \end{gathered}
\]
\datatitle{tab:masks}{The fourteen masks. The first is \(2^{10}+2^9+2^{12}+2^{11}=7680\)
from Figure~\ref{fig:transversal}.}
A mask is $\sum_{v\in P}2^v$. The split vertices are $0,13$, and the outside set is $\{5,7,11\}$. To check \eqref{eq:017-strict-dual}, iterate over all integers $0\le p<2^{14}$. Retain $p$ exactly when its bitwise intersection with every listed mask is nonzero. Compute each retained price by summing the prices at set bits. The $9{,}002$ retained masks consist of the listed fourteen of price $21$ and masks of price at least $24$. This verifies the inequalities and the equality criterion using integer arithmetic.

The standalone \texttt{checks/check\_barker.py} reconstructs the weighted masks from the projective plane and compares them with the canonical list under its declared relabeling. It checks all $2^{14}$ masks, recovers the weights independently by exact elimination on the incidence matrix, and enumerates the reduced orthogonal pair of Latin squares. The edge and weight corruption controls fail at the intersection and load checks, respectively. The Lean proof checks the dual condition by branching on vertices needed to meet an unsatisfied Barker edge and pruning partial masks whose price exceeds $21$. The integer check scans the full mask range directly.

\section{Probability and integer multiplicity}
For total probability one and maximum load at most \(7/23\), rescale by \(23/7\) and apply Theorem~\ref{thm:classification}. In this normalization the weights are \(m_A/69\).

\begin{corollary}\label{cor:replication}
Let \(N>0\) points have positive integer multiplicities on their distinct intersecting incidence patterns in fourteen indexed blocks. If every block contains at most \(7N/23\) points, then \(N=69k\) for a positive integer \(k\). After one relabeling of the blocks, each Barker pattern \(A\) has multiplicity \(k m_A\), and these are all the patterns. Conversely, these replications attain equality.
\end{corollary}
\begin{proof}
Divide the multiplicities by \(N\) to obtain probability weights. The pattern of Barker multiplicity five then has integer multiplicity \(5N/69\). Since \(5\) and \(69\) are coprime, \(69\) divides \(N\). All the other multiplicities follow from the same permutation. Replicating each point in the original covering \(k\) times gives the converse, using its pair coverage and its fourteen block sizes \(21k\). Once the block labels agree, the two point sets for each pattern have equal size. Bijections within these disjoint sets give a permutation of the points. In particular, the fourteen-block covering at \((69,21,2)\) is unique up to permutations of blocks and points.
\end{proof}

\section*{Concluding remarks}
The sparse argument finds a copy of Barker's covering. It is the strict
price test that makes it unique on the original support. For instance,
the transversal in Figure~\ref{fig:transversal} has price \(5+5+5+6=21\),
whereas every compatible extra edge costs at least \(24\). Equality
leaves no mass for such an edge.

\section*{Verification}

The two normalizations in \cite{lemma001} correspond to the declarations
\texttt{L14.mills\_eq\_seven\_twentyThree} and
\texttt{L14.fractional\_matching\_maximum}.

The main Lean declaration \texttt{Mills017.barker\_unique} quantifies over the full finite support and arbitrary real weights. The import of \texttt{L14.sparse} preserves mass and bounds each new load by its original load. The implementation uses a sparse Barker copy to build the strict dual certificate on the original support. Its exact inverse-incidence calculation recovers all fourteen weights. The probability and integer multiplicity formulations use the same physical incidence sums. The transitive axiom audit admits propositional extensionality, classical choice, and quotient soundness. The separate integer checker shares the canonical witness table for comparison and constructs its own projective plane, mask enumeration and exact linear solve.

The \href{https://github.com/troytsv/project-lemma/tree/mills-14-extremizers-v1.0.5/problems/017-mills-14-extremizers}{tagged source} includes the proof,
contracts and replay instructions. The archived La Jolla Coverings
Repository records Barker's construction \cite{barker,gordon}.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/mills-14-extremizers-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex developed the equality argument, implemented the computations, formalized the result and drafted the paper. Separate Codex sessions checked the argument and the scope of the formal theorem.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}